\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Primes in short intervals and residue classes of small rational height},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}

\newcommand{\F}{\mathbb F}
\newcommand{\ind}{\mathbf 1}

\newcommand{\R}{\mathbb R}

\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\E}{\mathbb E}
\newcommand{\ov}{\overline}

\newcommand{\cR}{\mathcal R}

\newcommand{\hc}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\les}{\mathrel{\ll_{\!o}}}
\newcommand{\ph}{\varphi}

\newcommand{\cc}{\mathcal C}
\newcommand{\cond}{\operatorname{cond}}

\makeatletter
\renewcommand*\l@section{\vskip2.8pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother

\newcommand{\cL}{\mathcal L}

\newcommand{\cI}{\mathcal I}
\begin{document}
\begin{center}
{\Large\bfseries Primes in short intervals and residue classes\\[3pt]
of small rational height\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Fix $0<\eta<1/96000$. We prove that there is a $\kappa>0$
such that for $X^{1-\kappa}\le H\le X$ and every $A>0$,
\[
  \sum_{q\le X^{1/2+\eta}}
  \max_{r\in\cR_q^+(X^\kappa)}
  \sup_{\substack{I\subseteq(0,X]\\ |I|\le H}}
  \abs{\sum_{\substack{p\in I\\p\equiv r\bmod q}}1
            -\frac{\pi(I)}{\ph(q)}}
               \ll_{\eta,A} \frac H{(\log X)^A}.
\]
Here $p$ runs over primes and $\pi(I)$ counts all the primes
in the interval $I$. The list $\cR_q^+(U)$ consists of
the units that reduce to a fraction of height at most $U$
modulo $q/d$ for some $d\mid q$, $d\le U$. The class
and the interval can be chosen separately for every modulus.
For example one may take $\eta=10^{-5}$. We impose no
condition on the factorization of $q$.

We prove a power saving for the von Mangoldt function
after removing characters of small conductor. A dilation
of one factor converts a rational class to an integer class.
This requires uniform estimates on both sides of the
square root in the resulting convolution. We combine
earlier estimates for products with a selection of factors
in Heath-Brown's identity. We restore the small conductors
by the short interval theorem of Perelli, Pintz and Salerno.
\end{abstract}
\tableofcontents
\clearpage
\section{Choosing the class after the modulus}\label{sec:classes}

For each odd modulus $q$ choose either the class of $1$ or
the class of $(q+1)/2$. The second representative can be
quite large. To count the primes $p$ in this class one can
instead test $2p\equiv1\bmod q$. Can we allow a growing
list of such tests at every modulus beyond the square root,
with an error small enough to use in a sieve?

Write $\ov b$ for the inverse of $b$ modulo $q$ when
$(b,q)=1$. For $U\ge1$ put
\[
  \cR_q(U)=\{a\ov b\bmod q: 1\le |a|\le U,\ 1\le b\le U,\
                            (ab,q)=1\}.
\]
Thus the rational height of a unit is the least possible
$\max(|a|,b)$ in such a representation. Modulo $1$ we use
the single class. If $q$ is prime and $q>2U^2$, two distinct
reduced fractions in the list give distinct classes. Indeed
their determinant is nonzero and smaller in modulus than $q$.
Counting positive coprime pairs on either side of the diagonal
and then taking both signs gives
\[
          \#\cR_q(U)=4\sum_{b\le U}\ph(b)-2
                       \sim \frac{12}{\pi^2}U^2
                         \qquad(U\to\infty).
\]
Here $\ph$ is Euler's totient. We take $U$ to be a small
fixed power of the scale of the primes.

\subsect{Lifting the class from a divisor}
We can give a further choice. For every $q$ we use the list
\begin{equation}\label{eq:lifts}
   \cR_q^+(U)=
      \{r\bmod q:(r,q)=1,\ \exists d\mid q,\ d\le U,\
                          r\bmod(q/d)\in\cR_{q/d}(U)\}.
\end{equation}
All lifts that are units are allowed. There are at most
$2U^2\sum_{d\mid q,\ d\le U}d\le2U^3\tau(q)$ classes,
where $\tau$ is the divisor function. For a prime $q>U$
the two lists agree.

In particular a unit $r$ belongs to the larger list
whenever
\[
               br\equiv a\bmod q,\qquad 1\le |a|,b\le U,
\]
even if $b$ has a common factor with $q$. Indeed
$d=(a,q)=(b,q)$, so division by $d$ gives a fraction
with invertible denominator modulo $q/d$. Conversely
every class in \eqref{eq:lifts} satisfies such a congruence
with bound $U^2$, by multiplying the two terms by $d$.

For $q\le U^2$ the larger list contains every unit. This
is immediate if $q\le U$. Otherwise the $\lfloor U\rfloor+1$
points $jr\bmod q$ for $0\le j\le U$ are distinct on
the circle of circumference $q$. Two consecutive points
have gap at most $q/(\lfloor U\rfloor+1)<U$. Subtraction
gives the congruence above, allowing either sign for $a$.

The two lists can differ for large $q$. Take $q=3p$ with $p>2U$ prime, $p\equiv1\bmod3$
and $U\ge3$. Then $r=p+1$ is a unit with $3r\equiv3\bmod q$.
It cannot be in $\cR_q(U)$, since reduction modulo $p$
would force $a=b$ and hence $r\equiv1\bmod q$.
In this example $3r\equiv3$ detects several lifts, and
we will count the primes in a single chosen lift.

\subsect{The prime estimate}
For an interval $I=(s,t]\subseteq(0,X]$ let
$\psi(I;q,r)$ be the sum of the von Mangoldt function
$\Lambda$ over the integers in the class of $r$ in $I$.
Let $\pi(I;q,r)$ count the primes in that class and
$\pi(I)$ count all primes in $I$. Put $|I|=t-s$.
\begin{thm}\label{th:primes}
For each $0<\eta<1/96000$ there exists $\kappa>0$ such
that for every $A>0$ and $X\ge3$,
\begin{equation}\label{eq:primes}
   \sum_{q\le X^{1/2+\eta}}
     \max_{r\in\cR_q^+(X^\kappa)}
     \sup_{I\subseteq(0,X]}
      \frac{\abs{\psi(I;q,r)-|I|/\ph(q)}}{X^{1-\kappa}+|I|}
                       \ll_{\eta,A} (\log X)^{-A}.
\end{equation}
The same holds with numerator
$\abs{\pi(I;q,r)-\pi(I)/\ph(q)}$.
\end{thm}

In particular the sum with the numerator alone over
intervals of length at most $H$ is $\ll_{\eta,A}H(\log X)^{-A}$
for $X^{1-\kappa}\le H\le X$. This holds with a maximum over
the left endpoint as well as over the length. The parameter
$\eta$ measures the gain in the range of moduli. We obtain
a much smaller exponent $\kappa$ for the height and the
shortening of the intervals.

\begin{cor}\label{cor:gaps}
Take $\eta,\kappa$ as in Theorem~\ref{th:primes}, and put
$Q=X^{1/2+\eta}$. For any $A>0$, all but
$O_{\eta,A}(Q(\log X)^{-A})$ moduli $q\le Q$ have the
following property. Every interval in $(0,X]$ of length
at least $X^{1-\kappa}$ contains a prime in every class
in $\cR_q^+(X^\kappa)$.
\end{cor}

\begin{proof}
The term $q=1$ in \eqref{eq:primes}, with the prime
powers of exponent at least two removed at a cost
$O(\sqrt X\log^2 X)$, gives $\pi(I)\gg |I|/\log X$ for
these intervals, taking $\kappa<1/4$. An exceptional
modulus contributes $\gg 1/(Q\log X)$ in the prime
version of \eqref{eq:primes}. Increase $A$ by one there.
\end{proof}

\subsect{Comparison with other choices of classes}
The Bombieri--Vinogradov theorem \cite{Bomb,Vino} allows
all reduced classes and variable upper endpoints up to
level $1/2$ with a logarithmic loss in the moduli.
Elliott and Halberstam \cite{EH} ask for all reduced
classes up to every fixed level less than one. The list
in Theorem~\ref{th:primes} can be very sparse even compared
with the units of a single prime modulus.

For comparison, Koukoulopoulos \cite[Theorem~1.3]{KoukShort}
gives a lower bound for the primes, weighted by $\log p$,
in $(n,n+h]$ in all reduced classes for almost all pairs
$q\le Q$, $n\le x$, when $Q^2\le h/x^{1/15+\eps}$ and
$2\le h\le x$. See also his Theorem~1.2 for an average
over the starting point. Corollary~\ref{cor:gaps} concerns
intervals of length at least $X^{1-\kappa}$ and a restricted
list of classes. Its exceptional set of moduli is independent
of the interval.

For moduli with factors of prescribed sizes, Maynard
\cite[Theorems~1.1--1.3]{May} considers respectively all
classes with a weaker error, classes subject to a compatibility
condition with arbitrary logarithmic saving, and all classes
for a minorant. See also Myung \cite[Theorems~1.6 and 1.7]{Myung}
for smooth moduli and certain products, and
\cite{Dilations} for further families of moduli with all
reduced classes. Our restriction here concerns only which
classes may be chosen at each modulus. Fractions with small
numerator and denominator occur already for smooth numbers
in Drappeau \cite[Theorem~1 and Corollary~1]{DrapFriable},
where the fraction is common to the moduli.

For a fixed nonzero integer $a$, work on primes beyond the
square root includes Bombieri, Friedlander and Iwaniec
\cite{BFI,BFII,BFIII,BFIcorr} and Maynard \cite{MayI}.
The rate of saving matters when comparing results on all
moduli coprime to $a$. Karalis and Cleveland
\cite[Theorem~1.1(b)]{KC} consider moduli up to $X^{1-\eps}$
with a saving of $(\log X)^{1/2-\eps}$ relative to $\pi(X)$
on a dyadic range at a common endpoint.

We describe the more recent preprints on the fixed class
with arbitrary logarithmic saving. The amplification in
\cite{Column} uses the multiplicity correction of Li
\cite[Lemma~4.3]{LiFixed}. The argument with four forms in
\cite{Complements,Zhou} brings the required uniformity
down to order three. Zhou \cite[Theorem~1.1]{Zhou} gives
$0<\eta<1/96\,000\,000$, in particular $\eta=10^{-8}$.
His analysis of a mixed cube is one of the inputs to
\cite{Cubic}, which gives $0<\eta<1/96000$ in the fixed
class. Theorem~\ref{th:primes} retains this last range,
including $\eta=10^{-5}$, while allowing both choices
inside the sum over moduli.

\subsect{Where a power saving is available}
All Dirichlet characters are extended by zero off the units.
For $(r,q)=1$ and $F\ge1$ write
\begin{equation}\label{eq:low}
 \begin{aligned}
 P_{q,F}(n;r)&=\frac1{\ph(q)}
       \sum_{\substack{\chi\bmod q\\ \cond(\chi)\le F}}
                          \chi(n)\ov{\chi(r)},\\
 E_{q,F}(n;r)&=\ind_{n\equiv r\bmod q}-P_{q,F}(n;r).
 \end{aligned}
\end{equation}
Here $\cond$ denotes the conductor. This is the projection
in \cite[(3.1)]{DrapFriable}. In particular $E_{q,1}$
compares a progression with the mean on the units.
The main estimate of the paper is the following.

\begin{thm}\label{th:power}
Let $0<\eta<1/96000$. For every sufficiently small fixed
$\nu>0$ in terms of $\eta$, there exist $\lambda,c>0$ such
that
\begin{equation}\label{eq:power}
 \sum_{q\le X^{1/2+\eta}}\max_{r\in\cR_q^+(X^\lambda)}
     \sup_{0\le y\le X}
     \abs{\sum_{n\le y}\Lambda(n)E_{q,X^\nu}(n;r)}
                                  \ll_{\eta,\nu}X^{1-c}.
\end{equation}
\end{thm}

A uniform logarithmic saving for each small fraction would
lose too much on summing over the list. We can afford this
sum for \eqref{eq:power}. When the small conductors are
restored in Section~\ref{sec:restore}, the maximum over
classes will already be available at the smaller moduli.

To see why a further uniformity issue arises, consider a
product $uvn$ with $u,v$ of size $x^{1/4}$ and $n$ of
size $x^{1/2}$. Replace $u$ by $bu$ in
$buvn\equiv a\bmod q$. The scale of the product is now
$bx$, and a modulus close to $\sqrt x$ can lie below
$\sqrt{bx}$ by a power. In Sections~\ref{sec:central}
and~\ref{sec:dilate} we check the amplification in this
range, keeping its dependence on $a$. The exponent
$\lambda$ in Theorem~\ref{th:power} is chosen only after
the saving for an individual fraction is known.
Section~\ref{sec:lifts} handles the extra choice of lift
using a character on a small factor of the modulus.

We use four previous preprints as analytic inputs. The short
factor estimate is \cite[Theorem~1.2]{Marked}, the estimate
for three groups is based on \cite[Theorem~1.2]{Levels},
and an interval estimate and an estimate for the regular
part of a convolution come from \cite{Numerators}.
For the central products we use the cubic norm and determinant
estimates of \cite{Cubic}. We detail the changes needed
in the ranges of two of these arguments. The selection in
Section~\ref{sec:select} explains how these estimates can be
used throughout Heath-Brown's identity with a power saving.

For the rest of the paper $n\sim N$ means $N<n\le2N$.
A divisor bound on a weight $u_n$ means
$|u_n|\le \tau(n)^B$ for some fixed
$B$, allowing fixed multiplicative constants. Constants in
estimates may depend on fixed exponents, divisor bounds and
support comparisons. We write $\les$ for an upper bound
allowing a subpower loss in the large parameter, that is,
$O_\eps(x^\eps)$ for every $\eps>0$ at scale $x$.

\section{Restoring the small conductors}\label{sec:restore}

We begin with a transfer that preserves the choices inside
the sum. In this section we can use all reduced classes.
Let $\cI$ be any nonempty family of intervals in $(0,X]$,
and put
\[
  B_h=\max_{(b,h)=1}\sup_{I\in\cI}
                     \abs{\psi(I;h,b)-|I|/\ph(h)} .
\]

\begin{lem}\label{lem:restore}
For $1\le F\le Z\le X$ and $\cL=\log(2X)$,
\begin{align}
  &\sum_{q\le Z}\max_{(r,q)=1}\sup_{I\in\cI}
   \abs{\sum_{n\in I}\Lambda(n)P_{q,F}(n;r)
                          -\frac{|I|}{\ph(q)}}\notag\\
  &\hspace{35mm}\ll \cL^2 \sum_{h\le F} B_h +F\cL^4 .
                                            \label{eq:transfer}
\end{align}
\end{lem}

\begin{proof}
Every character modulo $q$ is induced by a unique primitive
character of conductor dividing $q$. On the units, grouping
by conductor and using M\"obius inversion in character
orthogonality gives
\begin{equation}\label{eq:primitive}
 P_{q,F}(n;r)=\frac{\ind_{(n,q)=1}}{\ph(q)}
   \sum_{\substack{d\mid q\\d\le F}}\sum_{h\mid d}
        \mu(d/h)\ph(h)\ind_{n\equiv r\bmod h}.
\end{equation}
This holds also off the units by our convention. Thus the
quantity inside the absolute value in \eqref{eq:transfer} is
\[
  \frac1{\ph(q)}
   \sum_{\substack{d\mid q\\d\le F}}\sum_{h\mid d}
      \mu(d/h)\ph(h)
      \left(\sum_{\substack{n\in I,\ (n,q)=1\\n\equiv r\bmod h}}
             \Lambda(n)-\frac{|I|}{\ph(h)}\right).
\]
Indeed $\sum_{h\mid d}\mu(d/h)=\ind_{d=1}$.
Removing the coprimality in parentheses costs at most
$\omega(q)\log X\ll\cL^2$, by counting powers of each
prime dividing $q$. The rest is bounded by $B_h$.
Write $d=hk$ and $q=hkj$. For fixed $h$ the coefficient
after absolute values is at most
\[
   \ph(h)\sum_{k\le F/h}\sum_{j\le Z/(hk)}
      \frac1{\ph(hkj)}
     \le\sum_{k,j\le X}\frac1{\ph(k)\ph(j)}\ll\cL^2.
\]
We used $\ph(mn)\ge\ph(m)\ph(n)$ and
$\sum_{n\le X}1/\ph(n)\ll\cL$, the latter following
on expanding $n/\ph(n)=\sum_{d\mid n}\mu^2(d)/\ph(d)$.
Summing in $h$ proves the lemma.
\end{proof}

\begin{lem}\label{lem:pps}
Take all intervals of length at most $H$ in $(0,X]$. For
$0<\eps<2/5$, $X^{3/5+\eps}\le H\le X$ and
$F\le X^{1/20}$ we have, for every $A>0$,
\begin{equation}\label{eq:pps}
                     \sum_{h\le F} B_h\ll_{A,\eps} H\cL^{-A}.
\end{equation}
\end{lem}

\begin{proof}
Take $\theta=3/5+\eps/2$ and $\psi=1/10$ in the notation
of Perelli, Pintz and Salerno \cite[pp.~529--530, (2)
and the Theorem]{PPS}. Thus $\psi<\theta-1/2$.
At scale $t$ their estimate takes the maximum over the
reduced class, the left endpoint in $(t/2,t]$ and the
length up to $t^\theta$. The sum up to modulus
$t^\psi/(\log t)^B$ is $\ll_{A',\eps} t^\theta(\log t)^{-A'}$
with $B$ sufficiently large. The endpoint $t/2$ follows
by right continuity. Rounding endpoints, if needed, costs
$O(\log(2t))$ per modulus.

Use dyads $(t/2,t]$ with $t=X2^{-j}\ge X^{3/5}$, $j\ge0$.
Then $F\le t^\psi/(\log t)^B$ for large $X$.
Every intersection with one dyad is a union of at most
$1+H/t^\theta$ intervals covered by this estimate.
For each modulus we may use the same maximum for all the
pieces. Since $t^\theta\le H$, the cost for that dyad is
$\ll_{A',\eps}H\cL^{-A'}$. Take $A'=A+2$ and sum.
The initial segment left over has length at most $X^{3/5}$.
Counting integers in a progression and using $\Lambda(n)\le\log X$
gives a total $\ll X^{3/5}\cL^2+F\cL$ there.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:primes} from Theorem~\ref{th:power}]
Fix $\nu<1/20$ as in Theorem~\ref{th:power}. Choose
$0<\kappa<\min(c,\lambda,1/10)$ and let
$X^{1-\kappa}\le H\le X$. By subtraction of prefixes,
the contribution from $E_{q,X^\nu}$ with the supremum
over intervals of length at most $H$ is $\ll X^{1-c}$.
Apply Lemmas~\ref{lem:restore} and~\ref{lem:pps} with
$Z=X^{1/2+\eta}$, $F=X^\nu$ and, for example, $\eps=1/5$.
With extra logarithmic saving in \eqref{eq:pps} this gives
\begin{equation}\label{eq:short}
   \sum_{q\le Z}\max_{r\in\cR_q^+(X^\kappa)}
       \sup_{|I|\le H}\abs{\psi(I;q,r)-|I|/\ph(q)}
                                     \ll_{\eta,A}H\cL^{-A}.
\end{equation}

Write $\vartheta$ for the sum with just the primes,
weighted by their logarithms. We can replace $\psi$ by
$\vartheta$ in \eqref{eq:short}. A unit has at most
$4^{\omega(q)}$ square roots and $3^{\omega(q)}$ cube
roots modulo $q$ by the structure of the local unit groups.
Counting bases in these classes costs
$\les\sum_{q\le Z}(\sqrt X/q+1)$ for these two exponents.
For exponents at least four there are
$O(X^{1/4}\log X)$ bases with multiplicity per modulus.
The total cost is $\les X^{3/4+\eta}$.

Use the term $q=1$ and $\sum_{q\le Z}1/\ph(q)\ll\cL$
to replace $|I|$ by the total $\vartheta(I)$ in the
main term, increasing the initial precision. Partial
summation with $1/\log t$ on $[2,X]$ then gives the
prime version with $\pi(I)/\ph(q)$. The multiplier is bounded
and has bounded total variation there. The partial sums
involve only subintervals of $I$, including the first prime
when present.

Finally take lengths up to $X^{1-\kappa}$ in one group and
use dyadic groups up to $X$ above it. In each group the
denominator in \eqref{eq:primes} is at least half the upper
length bound. Sum the resulting estimates with $A+2$ in
place of $A$.
\end{proof}

\section{From rectangular products to the von Mangoldt function}
\label{sec:prod}

We work first at the scale $x$ of a single dyadic interval.
The estimates will hold for any polynomial conductor cutoff
in a short range. This will allow us to use the same cutoff
$X^\nu$ on every relevant dyadic interval in Theorem~\ref{th:power}.

\begin{prop}\label{prop:box}
Fix $0<\theta<1/96000$ and a divisor bound. Take at most
fourteen factors $m_i\sim X_i$ with $X_i\ge1$ and
$P=\prod_i X_i\asymp x$. Give them independent divisor-bounded
weights $c_i(m_i)$, the same for all moduli. If $X_i\ge P^{0.16}$,
require $c_i$ to be the indicator of a subinterval of its dyad.
For each sufficiently small fixed $\nu>0$ there exist
$\lambda_0,\sigma>0$ such that, uniformly for
\[
  1\le Q\le x^{1/2+\theta},\qquad
  x^\nu\le F\le x^{2\nu},\qquad 1\le |a|,b\le x^{\lambda_0},
\]
we have
\begin{equation}\label{eq:box}
 \sum_{\substack{q\sim Q\\(q,ab)=1}}
 \abs{\sum_{\mathbf m}
     \left(\prod_i c_i(m_i)\right)
       E_{q,F}\left(\prod_i m_i\,;a\ov b\right)}
                                     \ll x^{1-\sigma}.
\end{equation}
\end{prop}

The proposition is proved in Sections~\ref{sec:select}--\ref{sec:dilate}.
We separate the next step because some of the estimates
will be applied to twisted coefficients.

\begin{cor}\label{cor:lift}
Under the factor and size assumptions of Proposition~\ref{prop:box}
there are $\omega,\sigma_0>0$ such that
\begin{equation}\label{eq:boxmax}
 \sum_{q\sim Q}\max_{r\in\cR_q^+(x^\omega)}
  \abs{\sum_{\mathbf m}
     \left(\prod_i c_i(m_i)\right)
       E_{q,F}\left(\prod_i m_i\,;r\right)}
                                     \ll x^{1-\sigma_0}.
\end{equation}
\end{cor}

We prove the corollary in Section~\ref{sec:lifts}.
We can allow an extra factor $\log m_i$ on any interval
by partial summation, after a possible decrease of $\sigma_0$.
Here the supremum is taken over classes for a given box.
For partial summation the integral of the maximum bounds
the maximum of the integral in absolute value.

\subsect{Cutting across a box}
For $q\le X$ and an interval $J\subseteq(0,X]$, we have
uniformly in $F\ge1$ and the unit $r$
\begin{equation}\label{eq:cost}
   \sum_{n\in J}\left(\abs{P_{q,F}(n;r)}
                         +\ind_{n\equiv r\bmod q}\right)
                         \les |J|/q+1.
\end{equation}
Here the subpower loss is in $X$. To see this, use
\eqref{eq:primitive} and
$\ph(h)(|J|/h+1)\le |J|+q$. There are at most $\tau(q)^2$
pairs $(d,h)$, and $q/\ph(q)\ll\log(2q)$. In particular the
bound costs no power of $F$. It remains valid for a sum
over tuples with product in $J$ and with divisor-bounded
weights in absolute value. For each product $n$ we pay at
most a fixed power of $\tau(n)$, since the first $j-1$
entries of a $j$-tuple can each be chosen among the
divisors of $n$ and the last is then fixed.

\begin{proof}[Proof of Theorem~\ref{th:power} from Corollary~\ref{cor:lift}]
Fix $\eta<\theta<1/96000$ and $0<\alpha<1/4$ such that
\[
            1/2+\eta<(1-\alpha)(1/2+\theta).
\]
Use dyads $(x,2x]$ with $2x=X2^{-i}$, $i\ge0$, and
$x\ge X^{1-\alpha}$. The initial segment of length
$O(X^{1-\alpha})$ left over costs
$\les X^{1-\alpha}+X^{1/2+\eta}$ by \eqref{eq:cost},
even after the maxima. In the retained dyads
$X^{1/2+\eta}\le x^{1/2+\theta}$ and $X^\nu\in[x^\nu,x^{2\nu}]$.

Put $z=(2x)^{1/7}$, $\mu_z=\mu\ind_{[1,z]}$.
For $l\le2x$ we have Heath-Brown's identity
\cite[Lemma~1]{HB}
\begin{equation}\label{eq:HB}
 \Lambda(l)=\sum_{j=1}^7(-1)^{j-1}\binom7j
    \big(\mu_z^{*j}*\mathbf1^{*(j-1)}*\log\big)(l) .
\end{equation}
Here $*$ is Dirichlet convolution, $\delta_1$ its identity
and $\mathbf1$ the constant function. Indeed
$(\delta_1-\mu_z*\mathbf1)^{*7}$ vanishes on these integers,
and $\mathbf1*\Lambda=\log$.

Split each factor into dyads $(2^{i-1},2^i]$, $i\ge0$.
Suppress variables fixed at $1$, accounting for their weights.
On any box meeting $(x,2x]$ in the product we have
$P\asymp x$. All factors of $\mu_z$ have scale at most
$z<P^{0.16}$ for large $x$. Each remaining factor is free
on its interval, with a possible weight $\log m$.
Thus Corollary~\ref{cor:lift} applies, with $\sigma_0$
already decreased for this weight.

Subdivide each dyad into $O(x^w)$ intervals of endpoint
ratio at most $1+x^{-w}$, with $0<w<1/4$. For each
$q$, class and prefix $(x,y]$, $x\le y\le2x$, bound
the contribution of the small boxes wholly inside by
the sum of the absolute contributions of all the small
boxes in the original dyadic boxes meeting $(x,2x]$.
This upper bound is independent of $y$.
For $2\lambda<\omega$ we have $X^\lambda\le x^\omega$,
so the cost on a dyad of moduli, including the original
boxes, is by \eqref{eq:boxmax}
\[
                         \les x^{1-\sigma_0+14w}.
\]
All tuples in boxes crossing either boundary of the prefix
have product in two intervals of length $O(x^{1-w})$ around
$x$ and $y$. Apply \eqref{eq:cost} once to each such
interval for the chosen $q,r,y$. The original sum uses
only products in $(x,2x]$. Hence all boundary terms together
cost $\les x^{1-w}+X^{1/2+\eta}$ after summation over $q$.

Choose $w,\lambda>0$ so that $14w<\sigma_0/2$
and $2\lambda<\omega$. Summing over the logarithmically
many dyads in both variables now proves \eqref{eq:power}
with some $c>0$. The term $q=1$ vanishes for $E_{q,F}$.
\end{proof}

\section{Selecting the factors}\label{sec:select}

Fix $\theta$ as in Proposition~\ref{prop:box}. Choose
\begin{equation}\label{eq:params}
  \theta<\delta<\rho_0/48000<\rho/48000,\qquad
                   0<\rho<1/2.
\end{equation}
We will use a small $\tau_0>0$ depending only on these
parameters. For $Q<x^{1/2-\tau_0}$ the multiplicative
large sieve and the case of one long interval suffice,
as shown in Section~\ref{sec:edges}. We therefore work here
with
\begin{equation}\label{eq:Q}
              x^{1/2-\tau_0}\le Q\le x^{1/2+\theta}.
\end{equation}

Write all size exponents to base $P=\prod_i X_i$.
A group of factors of scale $D=\prod_{i\in\mathcal J}X_i$
gives a sequence supported on $(D,2^{14}D]$. On splitting
into a bounded number of dyads it has a divisor bound
depending only on the initial one. The new exponents
differ by $O(1/\log x)$, a point for which we keep fixed
margins. An empty group when needed denotes the integer $1$.

\subsect{Removing small factors}
If some group has exponent in $[0.0001,0.165]$, take it as
the short side in Lemma~\ref{lem:marked} below. Otherwise
all factors have exponent either $<0.0001$ or $>0.165$.
The product of all the former has exponent $r<0.0001$,
since the first partial sum reaching $0.0001$ would be
less than $0.0002$. Hence we are left with one auxiliary
coefficient of scale $P^r$ and $1\le j\le6$ intervals.
Call the largest interval exponent $f$.

If $f\ge0.495$, use Lemma~\ref{lem:long}. This covers $j=1,2$.
If $j=3$ and $f\le0.41$, use Lemma~\ref{lem:three}.
In the remaining cases attach the auxiliary factor to the
smallest interval and sort the resulting blocks by exponent.
We have
\begin{equation}\label{eq:sorted}
   0.496>t_1\ge\cdots\ge t_j>0.164,\qquad
             \sum_{i=1}^j t_i=1,\qquad 3\le j\le6.
\end{equation}
Also $t_1>0.41$ if $j=3$.

\subsect{Two groups on the longer side}
Choose disjoint groups of blocks of exponents $k\ge l$
and set $s=k+l$. The other blocks will form a single
group. We seek one of the following two alternatives.
\begin{enumerate}
\item\label{it:central} $1/2\le s\le1/2+\delta$ and $l>0.164$.
\item\label{it:triple} $s>1/2+\delta$, $k\le0.46$, $l>0.164$ and
\begin{equation}\label{eq:tests}
   s\le0.5995\qquad\text{or}\qquad
                    s\le0.601,\quad l\le0.201.
\end{equation}
\end{enumerate}
In the first case the two groups are of size at least
the power $3/10$ of the size of their product, with room
to spare. In the second case we can use dispersion for
three groups. For instance, four factors of exponent $1/4$
require the first case, while five of exponent $1/5$
give the limiting pair $s=0.6$, $l=0.2$ in the second test
of \eqref{eq:tests}.

\begin{lem}\label{lem:select}
For every list in \eqref{eq:sorted}, with $t_1>0.41$
when $j=3$, one of the two alternatives is available.
\end{lem}

\begin{proof}
For $j=3$ choose $k=t_2$, $l=t_3$. Then
$0.504<s<0.59$ and $k<0.426$. For $j=4$ and $t_1\ge0.399$
take $k=t_2+t_3$, $l=t_4$. We have
$0.504<s\le0.601$, $l\le0.601/3$ and $k<0.437$.

For the other lists choose the side of larger sum in the
following table, taking either in a tie. Each side gives
the two groups indicated by the outer addition. Order them
by size.
\[
\begin{array}{c@{\qquad}c@{\qquad}c}
 \toprule
  j& \text{First side}&\text{Second side}\\
 \midrule
  4&t_1+t_4&t_2+t_3\\
  5&t_1+t_2&(t_3+t_4)+t_5\\
  6&(t_1+t_2)+t_3&(t_4+t_5)+t_6\\
 \bottomrule
\end{array}
\]
For $j=4$ we now have $t_1<0.399$, so
\[
  t_1+t_4\le(1+2t_1)/3<0.59934,\qquad
  t_2+t_3\le2(1-t_4)/3<0.558.
\]
For $j=5$, $t_1+t_2<0.508$ and $t_3+t_4+t_5\le0.6$.
On the first side $t_1<0.344$. On the second $t_5\le0.2$
and $t_3+t_4<0.436$. For $j=6$ each side is smaller than
$0.508$, and each pair is smaller than $0.344$.
Thus every selected side has $k<0.46$, $l>0.164$, $s\ge1/2$
and satisfies \eqref{eq:tests}. Splitting at $1/2+\delta$
proves the lemma.
\end{proof}

\subsect{Order of the parameters}
In case~\ref{it:triple} use Lemma~\ref{lem:levels}.
The lower separation for $s$ there comes from
$\delta-\theta>0$. In case~\ref{it:central} use
Lemma~\ref{lem:dilate} with the longer side of nominal
scale $P^s$. In its notation $1\ll M/\sqrt x\ll
(\sqrt x)^{\rho_0/24000}$ by \eqref{eq:params}.
This proves Proposition~\ref{prop:box} subject to those
estimates and the ones in Section~\ref{sec:edges}.

More precisely, we first choose $\tau_0>0$ small enough
for Lemmas~\ref{lem:three}, \ref{lem:levels}
and~\ref{lem:dilate}. All three allow any smaller positive
choice. Fix the auxiliary conductor exponent in
Lemma~\ref{lem:marked} before taking $\nu$ sufficiently
small for every estimate. Then choose $\lambda_0$ small
enough for the two dilations and the fraction in
Lemma~\ref{lem:levels}. Finally take $\sigma$ smaller than
the finitely many savings. All comparisons with $x$ here
allow the fixed constants from regrouping.

\section{Small moduli, short factors and intervals}\label{sec:edges}

We give the estimates called for in Section~\ref{sec:select}.
Below, a power saving in \eqref{eq:box} means a bound
$O(x^{1-\sigma})$ for some $\sigma>0$ with the uniformities
of Proposition~\ref{prop:box}. We may decrease $\sigma$
from line to line.

\subsect{Moving the conductor cutoff}
For two groups with coefficients $u_m,v_n$ of divisor
bound at scales $M,N$ with $MN\asymp x$,
the contribution in absolute value of all the characters
of conductor $D<d\le2D$ in $P_{q,2D}-P_{q,D}$ is
\begin{equation}\label{eq:ls}
 \sum_{q\sim Q}\frac1{\ph(q)}
  \sum_{\substack{\chi\bmod q\\D<\cond(\chi)\le2D}}
      \abs{\sum_m u_m\chi(m)}\abs{\sum_n v_n\chi(n)}
 \les x/D+\sqrt xD+M\sqrt N+N\sqrt M .
\end{equation}
This holds also for any subset of the characters and
coefficients of size $x^{o(1)}$. As in \cite[(12.1)]{Cubic},
write $q=dj$ and impose coprimality to $j$ in each coefficient.
For fixed $j$ use $1/\ph(dj)\les 1/(Dj)$, Cauchy's
inequality and the multiplicative large sieve
\cite[Theorem~7.13]{IK} on primitive characters. The result is
\[
        \les (Dj)^{-1}
          \sqrt{(M+D^2)(N+D^2)MN}.
\]
Sum in $j\le2Q$ and expand the bound. The class may vary
freely here. In particular we may change a cutoff between
two sufficiently small fixed powers of $x$ with a power
saving whenever both factors have polynomial size.

\subsect{One interval}
For an interval of scale $M$ and a complementary
divisor-bounded sequence of scale $N\asymp x/M$, the cost
of $E_{q,1}$ in \eqref{eq:box} is $\les QN$. For each
fixed unit $n$ it suffices to count a progression in the
interval and use M\"obius inversion for the count of units.
The nonprincipal characters added in $P_{q,F}$ cost
\begin{equation}\label{eq:period}
                                  \les N F^2 .
\end{equation}
Indeed, for a character of conductor $d>1$ the interval
sum is $O(d\tau(q))$ by periodicity of the primitive
character after imposing coprimality by M\"obius inversion.
At most $F\tau(q)$ characters occur at each $q$.
Both estimates allow the maximum over the class.

\begin{lem}\label{lem:long}
If an interval has exponent $f\ge0.495$, we have a power
saving in \eqref{eq:box} for the full range of $Q$.
\end{lem}

\begin{proof}
For $f>0.501$ the bound $\les (Q+F^2)x^{1-f}$ suffices.
For $0.495\le f\le0.501$ apply
\cite[Theorem~1.2(ii)]{Numerators} with zero phase,
$M=P^f$ and $N$ a dyadic scale for the remaining group.
The total scale in that theorem is $MN$, comparable to
$x$, and $\mu_0=\log M/\log(MN)=f+O(1/\log x)$.
We have
\[
  37/76<0.495,\qquad 0.501<16/31,\qquad
                   \frac{16+38(0.495)}{69}>0.504 .
\]
Thus $2Q\le(MN)^{(16+38\mu_0)/69-\eps}$ for some fixed
$\eps>0$, with $\mu_0>37/76+\eps$. The local term in
that theorem vanishes because the rational phase has
denominator $1$. Normalizing the second sequence to have
quadratic norm at most $\sqrt N$ costs $x^{o(1)}$.
This treats $E_{q,1}$, and \eqref{eq:period} suffices
for the other characters.
\end{proof}

If $Q<x^{1/2-\tau_0}$ and the previous lemma does not
apply, every exponent is less than $0.495$. Stop a partial
sum of the exponents on first reaching $0.1$. Both this
sum and its complement are at least $0.1$. Orthogonality
expresses $E_{q,F}$ as the sum over characters of conductor
greater than $F$, divided by $\ph(q)$ and with the factor
$\ov{\chi(r)}$. Summing \eqref{eq:ls} for $F<d\le2Q$
gives a bound
\[
                           \les x/F+\sqrt x Q+x^{0.95}.
\]
This handles all the smaller moduli.

\subsect{Dilation}
For any unit $b$ modulo $q$, character multiplicativity
gives the exact identity
\begin{equation}\label{eq:dilate}
      E_{q,F}(w;a\ov b)=E_{q,F}(bw;a).
\end{equation}
Inserting $b$ into one variable replaces $u_m$ by
$u'_{m'}=\ind_{b\mid m'}u_{m'/b}$, interpreted as zero
away from the multiples of $b$. The divisor bound is
preserved, and the dyad has scale $bM$. We restrict to
$(q,ab)=1$ in \eqref{eq:dilate}. When applying a bound with
$(q,a)=1$ to the right side we can enlarge the set of
moduli after taking absolute values.

\begin{lem}\label{lem:marked}
Suppose some group has exponent in $[0.0001,0.165]$.
We have a power saving in \eqref{eq:box}.
\end{lem}

\begin{proof}
Let $N$ denote its dyadic scale and $M$ that of the
other group. Insert $b$ into the latter. Put
$x'=bMN$, $Z=(x')^{0.00003}$ and $\eps=0.00003$.
In \cite[Theorem~1.2]{Marked}, take the chosen divisor
of each $n$ to be $1$. The conditions to check are
\[
 (x')^\eps\le N\le(x')^{1/5},\quad
 (x')^\eps\frac{N^6}{x'}Z^{64/25}\le1
                  \le(x')^{-\eps}\frac N Z,\qquad
                  2Q\le\sqrt{x'Z}.
\]
For $\lambda_0$ sufficiently small these follow, including
the fixed dyadic comparison constants, from
\[
 \begin{gathered}
   0.00003+6(0.165)+(64/25)0.00003<1,\\
      0.00006<0.0001,\qquad 2\theta<0.00003 .
 \end{gathered}
\]
Fix a sufficiently small $0<\xi<0.001$ permitted by the
theorem. It gives a bound $\ll(x')^{1-\sigma_1}$,
$\sigma_1>0$, with conductor cutoff $(x')^\xi$ and
$1\le |a|\le(x')^\xi$. Require $2\nu<\xi$ and
$\lambda_0<\min(\sigma_1,\xi)/2$, also imposing the
preceding size requirements. The bound saves a power of
$x$. Return to the original weights by \eqref{eq:dilate}
at cutoff $(x')^\xi$ and use \eqref{eq:ls} to reach $F$.
Both groups have scale at least $x^{0.00009}$ and
$(x')^\xi\le x^{0.002}$, as required.
\end{proof}

\subsect{Three intervals of comparable length}
\begin{lem}\label{lem:three}
Suppose we have an auxiliary factor of scale $P^r$,
$0\le r<0.0001$, and three intervals with exponents
in $(0.165,0.41]$. Then \eqref{eq:box} holds with a
power saving under \eqref{eq:Q} for $0<\tau_0<10^{-5}$.
\end{lem}

\begin{proof}
By \eqref{eq:period} on the largest interval we need
only treat $E_{q,1}$. Write $q=du$ where $d$ is the product
of the exact prime powers in $q$ of exponent at least two.
There are $O(Qx^{-0.0005})$ moduli with $d>x^{0.001}$.
Indeed the reciprocal sum of powerful integers above $D$
is $O(D^{-1/2})$, by writing them as $v^2w^3$ and summing
first over $v$. The divisor bound at the full product gives
a cost $\les x/Q$ per such modulus.

Otherwise fix the auxiliary integer $l$. Only $(l,q)=1$
contributes, with class $a\ov{bl}$. We use the three-interval
calculation in \cite[Appendix~A, proof of Lemma~A.1]{Cubic}
based on \cite[Lemmas~20.1 and 20.2]{MayI}.
We recall the estimates to verify the lower limit in
\eqref{eq:Q}. The three interval scales $T_1\le T_2\le T_3$
satisfy $T_3\ll x^{0.41}$ and $T_1T_2\ll x^{2/3}$.
After completion, terms with a zero frequency cancel.
At nonzero frequencies the product of Ramanujan sums
from the mean costs $\les q^{-1}$ in total, by
$|\mathfrak c_q(h)|\le(q,h)$ and the bound $O(q/|h|)$
for each interval sum at a centred frequency $h$.
For a triple of remaining frequencies let $D$ be the
product of the primes of $u$ dividing at least one of
them, and $g$ the product of those dividing all three.
The contribution with $D>x^{0.01}$ is
$\les qd x^{-0.01}$ by the count of multiples in that
calculation. For $D\le x^{0.01}$ the rank-three correlation
estimate there bounds the contribution, up to subpower
factors and the maximum over patterns, by
\[
   qd^2g\left(\sqrt{T_3/q}+\sqrt{T_1T_2}\,q^{-3/4}
                       +(u/D)^{-1/4}\right).
\]
Here $u/D\ge x^{0.488}$, $d^2g\le x^{0.012}$ and the
first two exponents after multiplication by $d^2g$
are at most
\[
       0.205-0.249995+0.012,\qquad
                1/3-0.3749925+0.012,
\]
both below $-0.028$. Thus the cost per $l,q$ is
$\ll qx^{-0.008}$, uniformly in the chosen unit.
The aggregate $\les Q^2 x^{0.0001-0.008}$ suffices.
\end{proof}

\section{Three groups with product above the modulus}\label{sec:levels}

Here the product of the first two groups exceeds the modulus
by a fixed power. We will use the projected result for three
factors in \cite{Levels}. We need a small change to its lower
limit on the modulus. We first verify this change, independently
of the numerical selection in Section~\ref{sec:select}.

\subsect{The range in the dispersion estimate}
Let $KLM\asymp x$, $N=KL$, and consider three independent
divisor-bounded sequences on these dyads. Write
\[
  \begin{gathered}
   D=\max(1,NK/x),\qquad B=QN/x,\qquad \gamma=7/32,\\
   V=1+B^2/(LD),\qquad W=1+B^2K^2/(V L^3D^2).
  \end{gathered}
\]
We use $B$ for the frequency scale denoted by $F$ in
\cite[(1.6)]{Levels}. For a sufficiently small fixed
$\eps>0$, assume
\begin{gather}
 x^{0.499}\le Q\le x^{0.50002},\qquad
 x^{1/2}\le N\le x^{0.602},\qquad Q\le Nx^{-\eps},
                                            \label{eq:levelrange}\\
  x^{0.16}\le L\le x^{0.302},\qquad L\le K\le x^{0.46},
  \qquad
       \frac{QNL^3D^3}{x^2}V W^\gamma\le x^{-\eps}.
                                            \label{eq:leveltest}
\end{gather}
Then for some $\kappa_1>0$, uniformly for coprime
$a,b$ with $1\le |ab|\le x^{\kappa_1}$, $b>0$, and
$1\le Z\le x^{\kappa_1}$, we have
\begin{equation}\label{eq:levels}
 \sum_{\substack{q\sim Q\\(q,ab)=1}}
 \abs{\sum_{u,v,w}\alpha_u\beta_v\xi_w E_{q,Z}(uvw;a\ov b)}
 \ll x(\log x)^{O(1)}\left(Z^{-1/2}+\sqrt{Q/N}\right).
\end{equation}
The three variables have scales $K,L,M$, respectively.
For $Q\ge\sqrt x$ this is \cite[Theorem~1.2]{Levels}.
The stated lower end in that theorem is $\sqrt x$ divided
by a fixed power of $\log x$.

\begin{proof}[Verification of \eqref{eq:levels} below the square root]
We give the changes to the proof of
\cite[(1.8), Sections~7--11]{Levels}. In the next four
paragraphs we use the letters of those sections, writing
$\nu_1$ for their first small exponent, to distinguish it
from the conductor exponent of Proposition~\ref{prop:box}.
Take $\nu_1<\min(1/200,\eps/20)$ and then $\xi_0,\kappa_1$
successively sufficiently small, as there. Losses of the
form $x^{O(\xi_0)+o(1)}$ below have fixed implicit constants.

In Section~7 the initial size bounds (7.1) follow directly,
since $N\le x^{0.602}$, $M\gg x^{0.398}$, the other two
lengths have polynomial lower bounds and $L^3<x$.
The auxiliary parameter $E$ is $1$ for $NK/x\le x^{-\nu_1}$
and $x^{2\nu_1}D$ otherwise. We have
\[
 E\le x^{2\nu_1}D,\quad NK/(xE)\le x^{-\nu_1},\qquad
 QE/N\le
 \begin{cases}
     Q/N & (E=1),\\
     x^{3\nu_1-\eps} & (E>1).
 \end{cases}
\]
Indeed in the second case $D\le x^{\nu_1}NK/x$ and
$QK\le x^{1-\eps}$. These are (7.2). The insertion of the
auxiliary modulus, the centering identity (7.5) and the
zero frequency (7.9) use these bounds, the divisor moment
(7.4) and the large sieve with conductors at most $6QE$.

In Section~8 the two mixed terms with the projection have
relative cost at most
$x^{3\kappa_1+o(1)}(N^{3/2}/x+Q/x)$, where $N^{3/2}/x\le
x^{-0.097}$. The near and common-divisor contributions
use $QE\ll N$ and (7.2). The cutoff in (8.1) is
$H_0=3(Q/M)(\log x)^5$. If $H_0<1$ there is no nonzero
frequency. Otherwise (9.4) in Section~9 gives
\[
             RE\ll |a|N/Q,\qquad H\ll B(\log x)^5
\]
for the size $R$ of the quotient and the frequency size
$H$. These follow from the product lengths and Poisson
summation, respectively.

For (10.1) in Section~10, up to the indicated losses, we have
\[
 \frac{RE}{L}\ll\frac KQ,\quad
 \frac HL\ll\frac{QK}x,\quad
 \frac{HR}{L}\ll\frac{NK}{xE},\quad
 HRE\ll N^2/x,\quad RE^2\ll(N/Q)^2 .
\]
Here $K/Q\le x^{-0.039}$, $QK/x\le x^{-0.03998}$ and
$(N/Q)^2\le N$. These give all the required margins.
When the phase numerator $m$ in that section vanishes,
the term $1$ in the count $O(1+N_c/(rE))$ is absorbed
since $N_c\gg N x^{-2\xi_0}$ and $rE\ll |a|N/Q$.
The cost relative to $K^2L^3$ is bounded by $RH/L$
up to the same losses. The zero frequency upon completing
the sum in $k$ costs at most $Q^2N/x^2\le x^{-0.39796}$
before these losses.

In Section~11, for equal indices use $K\le\sqrt x$ to bound
the ratio there before the losses by
\[
    \frac{N^{5/2}}{Q^{1/2}x^{3/2}}x^{7/64}
          \le x^{1.505-0.2495-1.5+7/64}\le x^{-0.135}.
\]
For distinct indices the bound (11.7), summed as at the
end of Section~11 using the displayed bounds for $RE,H$,
requires a saving in
\[
   \frac{QNL^3E^3}{x^2}
   \left(1+\frac{B^2}{LE}\right)^{1-\gamma}
   \left(1+\frac{B^2}{LE}+\frac{B^2K^2}{L^3E^2}\right)^\gamma.
\]
Since $D\le E\le x^{2\nu_1}D$, this is at most
$x^{6\nu_1-\eps}$ by \eqref{eq:leveltest}. These estimates
retain the margins used there to choose $\xi_0$ and then
$\kappa_1$. The terms with $Z^{-1}+Q/N$ in (7.8)
give \eqref{eq:levels} by (7.6). No Siegel--Walfisz
hypothesis is used.
\end{proof}

\begin{lem}\label{lem:levels}
In case~\ref{it:triple} of Section~\ref{sec:select} we
have a power saving in \eqref{eq:box} for \eqref{eq:Q}
with $0<\tau_0<10^{-5}$.
\end{lem}

\begin{proof}
Take $K,L$ to be the dyadic scales of the two groups of
exponents $k,l$, interchanging them if necessary to have
$K\ge L$. The proof of Lemma~\ref{lem:select} gives
$k\le0.437$ for the selected pairs. Hence the length bounds
in \eqref{eq:levelrange}--\eqref{eq:leveltest} hold for large
$x$, since $s>1/2+\delta$ and $\theta<\delta$.

To check the last inequality put $z=NK/(xD)\le1$. Then
\[
  V=1+(Q^2/x)z\le 1+x^{0.00004},\qquad
  W=1+\frac{Q^2 z^2}{V L^3}\le1+\frac x{L^3}.
\]
For $D>1$ the first factor of the test is $QN^7/x^5$.
Its exponent is at most $0.50002+7(0.601)-5+o(1)$.
For $D=1$ and $l\le0.201$ the exponent of $QNL^3/x^2$
is at most $0.50002+0.601+3(0.201)-2+o(1)$.
Adding $0.00004+7/32$ leaves both below $-0.07$.

Finally take $D=1$ and $s\le0.5995$. At fixed $N$ we have
\[
       L^3 V W^\gamma\le
        L^3(1+B^2/L)(1+B^2N^2/L^5)^\gamma .
\]
The right side increases in $L$, since $3-1-5\gamma>0$.
At $L=\sqrt N$ both extra terms in parentheses are
$Q^2N^{3/2}/x^2=o(1)$. Now
\[
       QN^{5/2}/x^2\le
                x^{0.50002+(5/2)0.5995-2+o(1)}
                \le x^{-0.001}.
\]
The test follows for a small fixed $\eps>0$, which also
accounts for the separation $\delta-\theta$.

Reduce the fraction and enlarge the set of moduli to those
coprime to the reduced numerator and denominator. Take
$Z=F$ in \eqref{eq:levels}, with $2\nu,2\lambda_0<\kappa_1$.
Both terms in its upper bound save a power.
\end{proof}

\section{Amplification on both sides of the square root}\label{sec:central}

The shift in \eqref{eq:dilate} can depend on the scale, and
the modulus can fall a little below the new square root.
We verify both uniformities for the estimate on the
part of a convolution with small cubic norm.

In this section write
\begin{gather}
  0<\rho<1/2,\qquad \epsilon=(1-2\rho)/24,\qquad
  \zeta=\epsilon/4,\qquad L=Y^{1/24000},\notag\\
  MN\asymp Y^2,\quad S=M/Y,\quad T=Q/Y,\qquad
  1\ll S\ll L^\rho,\quad L^{-\zeta}\le T\ll L^\rho,
  \quad 1\le |a|\le L^\zeta .                            \label{eq:size}
\end{gather}
Use the Gowers norm on $\F_p$ with probability measure,
so that
\[
  \norm f_{U^3(\F_p)}^8=
     \E_{t,h_1,h_2,h_3\in\F_p}
          \prod_{\omega\in\{0,1\}^3}
              \cc^{|\omega|} f(t+\omega\cdot h),
\]
where $\cc$ is complex conjugation. We view functions on
short intervals of integers as functions on the field by
zero extension in centred representatives.

\begin{lem}\label{lem:raw}
Let \eqref{eq:size} hold. Suppose $p_0\asymp M$ is prime,
$p_0>10M$, and $f,\xi$ are bounded by one, supported on
$m\sim M,n\sim N$, respectively. If
$\norm f_{U^3(\F_{p_0})}\le Y^{-1/2200}$, then
\begin{equation}\label{eq:raw}
 \sum_{\substack{q\sim Q\\(q,a)=1}}
      \abs{\sum_{mn\equiv a\bmod q} f(m)\xi_n}
        \ll Y^{2-\beta},\qquad \beta=\frac{1-2\rho}{1200000}.
\end{equation}
The exponent $\beta$ can be increased slightly in terms
of $\rho$.
\end{lem}

\begin{proof}
We use the three Cauchy inequalities in
\cite[Sections~7--8, proof of Proposition~6.3]{Cubic}
and the estimate for a determinant
\cite[Proposition~8.2]{Cubic}. We recall the variables
to specify which counts change. In this section $\les$
allows factors $Y^{o(1)}$.

\subsect{The first square}
Group by $q_1p\equiv q_2\ell\bmod n$ for the amplifying
primes $p,\ell\sim L$ as in \cite[(7.1)]{Cubic}.
For the two congruences $mn\equiv a\bmod q_1$,
$m_2n\equiv a\bmod q_2$ put
\[
    U=\max(1,S/T),\quad V=\max(1,T/S),\qquad W_0=Y^2L^2 S^2 .
\]
The two initial costs $NQLU^2$ and $Q^2LU^2$ up to
subpower factors, for equality of the two products and
for the excluded shared primes, divided by $W_0$ are
\[
  \frac{TU^2}{LS^3}\ll L^{\rho-1}+L^{\zeta-1},\qquad
  \frac{T^2U^2}{LS^2}\ll L^{2\rho-1}.
\]
In the remaining terms write $q_1=gs,q_2=gt$ with
$(s,t)=1$, $sp-t\ell=rn$ with $r\ne0$, and use
\[
  g\sim G,\qquad |r|\sim R=\frac{LST}{GB},\qquad (m,r)\sim H .
\]
Here $G,B,H\gg1$ are dyadic parameters up to fixed
multipliers. The divisor count \cite[(7.3)]{Cubic} uses
$mn-a\ne0$, automatic in \eqref{eq:size}. We may restrict
to $GBH\le V L^\epsilon$ at relative cost
$\les L^{-\epsilon}$.

\subsect{The second square}
Retain $g,s,t,\ell$ outside the square, with scale
$V_0=W_0^2G/(Q^2L)$. Use primes on variables for the
second copy. The solution $su-tv=a$, $1\le u\le t$ gives
$\ell m=js+rv$, $pm_2=kt+ru$, with the lifts in
\cite[(7.6)]{Cubic}. Put $J=LGS/T$. Then
\[
 \begin{aligned}
 R&\gg L^{1-\epsilon}ST/V\gg L^{1-\epsilon-\zeta},
                  & R&\ll L^{1+2\rho},\\
 J&\gg L^{1-\rho},
                  & J&\ll L^{1+\epsilon}U
                         \ll L^{1+\epsilon+\rho+\zeta}.
 \end{aligned}
\]
In particular $R\ge L^{1-2\epsilon}$,
$J\ge L^{1/2+3\epsilon}$, $R,J\ll L^2$ and $H=o(J)$.
Also $s,t\gg YL^{-2}$, so $|a|/(st)=o(\min(1,J/R))$.
The intervals of length $O(J)$ in \cite[(7.8)]{Cubic}
therefore still suffice.

The estimate in \cite[Lemma~7.1]{Cubic} for $tv\equiv-a\bmod s$
is uniform here. The completed Kloosterman sums have the
same greatest common divisor in the Weil bound because
$(s,a)=1$. The density term for the two progressions
of modulus $D\le L^{12}$ and relative interval length
$\Delta\ge L^{-3}$ dominates the error $s^{1/2+o(1)}$.
Thus the first count with congruences in
\cite[(7.9)]{Cubic} is still $\les W_0 G/H$.

For $d=(jr'-j'r)/\ell=0$ the count of $n'$ for given $m'$
is $O(1+N/Q)\ll L^\zeta$. The relative cost of all the
omissions before \cite[Lemma~7.2]{Cubic} becomes
\[
    \les \frac{(T/S)^2}{L}(U L^\zeta+U^2/H)
                             \ll L^{2\rho+\zeta-1}.
\]
For the remaining count that lemma uses $J/g\gg LS/T\gg1$
and the slope estimate (7.12), whose error
$L^{-1/2+2\epsilon}$ is absorbed since $J\ge L^{1/2+3\epsilon}$.
The progression modulus there is at most
$O(L^3R^2G)\le L^{12}$. Hence the remaining number
of terms is $\les V_0 G$.

\subsect{The third square}
In the notation of \cite[(8.1)--(8.4)]{Cubic} the two
columns are
\[
       X_1=(m,m')^t,\qquad Z_1=(jt+ru,j't+r'u)^t,
                 \qquad \det(X_1,Z_1)=ad .
\]
We have $0<|d|\ll LS^2$, and the entries of $Z_1$ are
of order $LM$ by $s(jt+ru)=t\ell m+ar$ and its primed
version. The reciprocal weight $1/|d|$ in Cauchy's
inequality gives scale $A_0=V_0^2/(M^2L)$.
The proof of \cite[Lemma~8.1]{Cubic} bounding the
multiplicity for two prescribed directions is uniform,
since the integers counted by divisors there have polynomial
size and $mn-a\ne0$. Thus the terms with two repeated
directions cost $\les L S^2 V_0G=A_0 T^2/L$.

For the other terms, the first bound of
\cite[(8.6)]{Cubic} for the number of pairs of parameters
is unchanged. Using $G/T\ll L^{\epsilon+\zeta}$
in its second bound gives
\[
   \les G^2 L^5 R^3 J^4 (R+J)^3
      \ll G^2L^{15} S^{10}(T^2+L^{4\epsilon+4\zeta}).
\]
Indeed $G/T\le V L^\epsilon/T$ and
$(R/(LS))(J/(LS))=1/B\ll1$.

We verify the limits in \cite[Proposition~8.2]{Cubic}.
The determinant and a common period $m_0$ for the
congruences in the two copies satisfy
\begin{align*}
 |ad|&\ll L^{1+2\rho+\zeta}<L^2,\\
 m_0&\ll |a|G^2 L^8 R^4 |d|
      \ll |a|L^{13}S^6T^4
      \ll L^{13+10\rho+\zeta}< L^{18}.
\end{align*}
In the period the factor $|a|$ occurs only once, common
to both copies, as does $|d|$. The conditions of
coprimality with $a$ retain Fourier mass $Y^{o(1)}$
by M\"obius inversion. The normals, numerator rows and
denominators are bounded respectively by
$O(L(R+J))$, $O(R(R+J))$, $O(L^3 S^2)$, all below $L^4$
since $RJ\ll L^2 S^2$ and $\rho<1/2$. Thus the bound
$Y^{2+o(1)}L^{-35/2}$ applies to each pair with at least
three directions. Including $|d|\ll LS^2$ and dividing
by $A_0$, the cost is
\[
       \les L^{-13/2}S^6T^4(T^2+L^{4\epsilon+4\zeta})
                                       \ll L^{-1/2}
\]
because $12\rho+4\epsilon+4\zeta<6$.

In the original sum divided by $Y^2$, relative errors at
scales $W_0,V_0,A_0$ enter with powers $1/2,1/4,1/8$,
respectively, up to subpower factors. Indeed the three
Cauchy inequalities have multipliers $N^2/L^2$, $Q^2L/G$
and $M^2L$ on the expanded squares. Thus we can save
any power of $Y$ with exponent strictly below
\[
    \frac1{24000}\min\big(\epsilon/2,(1-2\rho-\zeta)/8,1/16\big)
           =\frac{\epsilon}{48000}>\beta.
\]
This proves \eqref{eq:raw}.
\end{proof}

\section{The central convolution and its dilation}\label{sec:dilate}

We keep \eqref{eq:size} and the value of $\beta$ from
Lemma~\ref{lem:raw}. In this section $R$ will be a
conductor cutoff.

\begin{prop}\label{prop:central}
Let $M=M_1M_2$, $\min(M_1,M_2)\ge M^{3/10}$. For
divisor-bounded coefficients at scales $M_1,M_2,N$ put
$C=\alpha_1*\alpha_2$. With $W=M^{1/2700}$,
\begin{equation}\label{eq:central}
  \sum_{\substack{q\sim Q\\(q,a)=1}}
   \abs{\sum_{m,n} C(m)\xi_n E_{q,W}(mn;a)}
                                  \ll Y^{2-\beta}.
\end{equation}
\end{prop}

\begin{proof}
This is the extension of \cite[Theorem~6.1]{Cubic}
to \eqref{eq:size}. We give the remaining estimates to
track the powers of $Q$ and the conductor thresholds.

\subsect{The part with small cubic norm}
Take the model $G_R$ of \cite[(1.3)]{Cubic} at scale $M$
with $R=M^{1/270}$. Explicitly, with $e(t)=\exp(2\pi i t)$,
\[
 G_R(m)=\Psi(m/M)\sum_{k\le R}\sum_{l\ge1}
       \frac{C(l)}l\,\mathfrak c_k(m-l)
       \int_{\R}\Phi(t/(100R)) e(t\log(m/l))\dd t
\]
for $m>0$, extended by zero otherwise. Here $\mathfrak c_k$
is the Ramanujan sum over unit frequencies modulo $k$,
and $\Psi,\Phi$ are smooth with compact support in
$(1/2,5)$ and $(-1,1)$, equal to one on $[1,4]$ and
$[-1/4,1/4]$, respectively. Take a prime $4000M<p_0<8000M$.

By \cite[Theorem~1.2 and Lemmas~5.1--5.2]{Cubic} we have
\[
 \begin{gathered}
   \norm{G_R}_\infty\les1,\qquad
   \norm{C-G_R}_{U^3(\F_{p_0})}\les M^{-1/2160},\\
   \sup_{\xi\in\R}\abs{\sum_m(C-G_R)(m)e(\xi m)}
                            \les MR^{-1/2}.
 \end{gathered}
\]
Indeed $1/270<(3/10)/63$, and divisor bounds cost only
subpower factors. These bounds persist on restriction
to any subinterval of $(M,4M]$ by the logarithmic
Fourier mass of an interval and invariance of $U^3$
under linear modulation. Restrict both terms to $(M,4M]$
and use its two dyads. Replacing $M$ by $2M$ on the second
preserves \eqref{eq:size} and $p_0>10(2M)$.
By Lemma~\ref{lem:raw}, after
normalizing by subpower majorants at least one, the
progression contribution of $C-G_R$ is $\ll Y^{2-\beta}$.
Here $1/2160>1/2200$ and we use the strict margin in
the saving of that lemma.

For a character modulo $q$ of conductor $d\le W$,
separate at most $d$ residue classes modulo $d$ and impose
coprimality by M\"obius inversion. The indicator of each
nonempty intersection is periodic with additive Fourier
mass one on its period. Its frequencies are real, as
allowed in the linear estimate. This gives
$\abs{\sum_m(C-G_R)(m)\chi(m)}\les dMR^{-1/2}$.
There are at most $W\tau(q)$ characters, so the cost
of the projection on this part is $\les MNW^2 R^{-1/2}$.
On $G_R$ we can increase the cutoff from $W$ to $R$
by \eqref{eq:ls}, at cost
$\les Y^2/W+YR+M\sqrt N+N\sqrt M$.

\subsect{The regular part}
The proof of \cite[Proposition~12.1]{Cubic} gives
a saving of $Y^{0.001}$ also in the present range.
We verify this directly. Expand $G_R$ into phases
$e(hm/k)$, $k\le R$, $(h,k)=1$, with smooth envelopes.
The sum of their suprema and total variations is
$\les R^3$, as in \cite[Sections~5 and 12]{Cubic}.
For example the kernel in the display defining $G_R$
is $100R$ times a Schwartz function of $100R\log(m/l)$.
Its supremum and total variation cost $O(R)$ per $l$,
and $\sum_l |C(l)|/l\les1$. There are $O(R^2)$
frequencies. Thus it suffices to treat a single phase on
an interval $J\subseteq(M,4M]$ and pay the factor
$\les R^3$.

For $(n,q)=1$ the complete means of the progression and
projection times this phase agree, both being
\[
           q^{-1}\ind_{k\mid q}\,e(ha\ov n/k),
\]
where the inverse is taken modulo $q$ when $k\mid q$.
If $k\nmid q$ the lifts cancel. Otherwise on units the
phase is a function modulo $k$, so its character expansion
uses only conductors dividing $k$. For nonunit $n$ both
terms vanish. After the mean, the projection costs
$\les NR^3$ per phase, by splitting coprimality and using
periods at most $R^2$ for the primitive characters times
the phase, with at most $R\tau(q)$ characters at $q$.

For the progression write
\[
   K_q(c)=\sum_{(n,q)=1}\xi_n e(c\ov n/q),\qquad
   w_q(j)=\frac1q\sum_{m\in J}e((h/k-j/q)m).
\]
After the mean we sum $w_q(j)K_q(aj)$ over $j\bmod q$
with $j/q\not\equiv h/k\bmod1$. Put $D_0=Y^{1/40}$.
When $d=q/(q,j)\le D_0$ the distance is at least $1/(kd)$,
so $|w_q(j)|\ll kd/q$. There are at most $D_0\tau(q)$
such $j$. Their total cost per phase is $\les NkD_0^2$.
For the remaining $j$ we have $q/(q,aj)>D_0$, and
$\sum_j|w_q(j)|\ll\log(2q)+M/q$ by geometric summation.
Apply Cauchy's inequality in $q$ and
\cite[Theorem~2.1]{Numerators} with the maximum over
the numerator. This gives per phase
\[
  \les QN(1+M/Q)
       \left[Q^{-1/80}(Q/N)^{1/5}
                  +N^{-1/34}+D_0^{-1/2}\right].
\]
In \eqref{eq:size}, $Q/N\ll Y^{1/24000}$,
$M/Q\ll Y^{1/48000}$ since $\rho+\zeta<1/2$, and
$QN+MN\ll Y^{2+1/48000}$. Each term in brackets is
$O(Y^{-0.01247})$, using $Q\ge Y L^{-\zeta}$.
Since $R^3\ll Y^{0.01112}$ the resulting bound including
all the preceding errors for the regular part is
$O(Y^{2-0.001})$ at cutoff $R$. This proves
\eqref{eq:central}.
\end{proof}

\begin{lem}\label{lem:dilate}
In case~\ref{it:central} of Section~\ref{sec:select},
\eqref{eq:box} holds with a power saving for
\eqref{eq:Q} with $\tau_0>0$ sufficiently small.
\end{lem}

\begin{proof}
Let $Y=\sqrt x$, $M=M_1M_2$, $MN\asymp x$ and
$M_1\le M_2$ be the scales after regrouping. We have
$1\ll M/Y\ll L^{\rho_0}$, $M_1\ge M^{3/10}$ and
$M_2\ge M^{1/2}$, as seen in Section~\ref{sec:select}.
By \eqref{eq:dilate}, insert the denominator $b$ into the
factor at scale $M_1$. The new parameters are
\[
    M'=bM,\quad Y'=\sqrt b\,Y,\quad L'=(Y')^{1/24000},
       \quad S'=\sqrt b\,M/Y,\quad T'=Q/(\sqrt b\,Y).
\]
In particular $bM_1\ge(M')^{3/10}$ and
$M_2\ge M^{1/2}\ge(M')^{3/10}$ for small $\lambda_0$.
This is the reason for dilating the shorter factor.
Choose $\tau_0$ and then $\lambda_0$ small enough that
\[
  48000(\tau_0+\lambda_0/2)<\zeta,\qquad
  48000\lambda_0<\min(\zeta,\rho-\rho_0),\qquad
                       \lambda_0<\beta/4.
\]
The lower bound on $T'$ follows from
$T'\ge x^{-\tau_0-\lambda_0/2}\ge(L')^{-\zeta}$.
Also $|a|\le(L')^\zeta$, $S'\ll (L')^\rho$ and
$T'\ll (L')^\rho$ since $48000\theta<\rho_0$.
All the hypotheses of Proposition~\ref{prop:central}
hold at the new scale. The cost at cutoff $W'=(M')^{1/2700}$
is therefore
\[
       \ll (Y')^{2-\beta}=(bx)^{1-\beta/2}
                             \le x^{1-\beta/2+\lambda_0}.
\]
Undo the dilation before changing the cutoff. Take
$0<\nu<1/20000$, so $x^\nu\le F\le x^{2\nu}<W'$.
On the original groups $M,N$ the cost of the change to
$F$ by \eqref{eq:ls} is $\les x^{1-\nu}$, since
$M,N\ge x^{0.49}$ and $W'<x^{0.001}$. This saves a power
and completes the proof.
\end{proof}

\section{Allowing every lift on a small factor}\label{sec:lifts}

We prove Corollary~\ref{cor:lift}. In the argument for the
common fraction, the selection of factors was independent
of both the fraction and the coefficients. To exploit this,
we must decide which estimate to use before introducing
a character twist. A twisted interval would no longer
be an interval with constant weight.

\subsect{An identity at coprime factors}
If $q=Dm$, $(D,m)=1$ and $D\le F$, then
\begin{equation}\label{eq:splitcond}
 E_{Dm,F}(n;r)=\frac1{\ph(D)}
  \sum_{\chi\bmod D}\chi(n)\ov{\chi(r)}
            E_{m,F/f_\chi}(n;r\bmod m),
                 \qquad f_\chi=\cond(\chi).
\end{equation}
Indeed every character modulo $q$ is a unique product of
characters modulo $D$ and $m$. Their conductors multiply, by
the local decomposition at primes. Expanding each side
over the characters of conductor greater than $F$
gives the identity on the units. Both sides vanish off
the units. The lift of $r\bmod m$ enters only through
a factor of modulus one in each summand.

\subsect{Which estimates can be twisted?}
Choose $\tau_0$ as in Section~\ref{sec:select}. For
$Q<x^{1/2-\tau_0/2}$ use the small-modulus argument
of Section~\ref{sec:edges} with $\tau_0/2$.
For $Q\ge x^{1/2-\tau_0/2}$ make the selection in
Section~\ref{sec:select}. If it calls for
Lemma~\ref{lem:long} or~\ref{lem:three}, use that lemma
at the original modulus. In all these cases the bounds
already permit a different arbitrary unit for each $q$.
In particular the sum over the auxiliary variable in
Lemma~\ref{lem:three} was taken after absolute values.

In each remaining case the selection uses
Lemma~\ref{lem:marked}, \ref{lem:levels} or~\ref{lem:dilate}.
These estimates allow arbitrary divisor-bounded coefficients
on each of their factors. They give a common saving
$x^{-\sigma}$ relative to $x$ for a common fraction of
height at most $x^{\lambda_0}$ over any dyad of scale
in \eqref{eq:Q} with cutoff in $[x^{\nu/2},x^{2\nu}]$.
Indeed we may take the smaller savings and height ranges
for the two successive choices $\nu/2,\nu$.
Choose $\omega>0$ sufficiently small that
\[
  2\omega<\min(\tau_0/2,\nu/2),\qquad
       4\omega<\sigma/2,\qquad \omega<\lambda_0 .
\]

\subsect{Passing to coprime factors}
Let $e(q)$ be the product of the exact prime powers in
$q$ of exponent at least two. As in Lemma~\ref{lem:three},
there are $O(Qx^{-\omega/2})$ moduli $q\sim Q$ with
$e(q)>x^\omega$. By \eqref{eq:cost} and the divisor bound
on the complete product, their total cost is
$\les x^{1-\omega/2}$ for arbitrary classes. Here one
can take $X$ in \eqref{eq:cost} to be a fixed multiple
of $x$ containing all the products.

For each remaining $q$ choose a maximizing $r$ in
\eqref{eq:boxmax} and one witness $d,a,b$ in
\eqref{eq:lifts}. Take $D$ to be the product of the exact
prime powers in $q$ at primes dividing $d$. Then
\[
   d\mid D,\quad D\le d\,e(q)\le x^{2\omega},\qquad
   m=q/D,\quad (m,D)=1,\quad m\mid q/d.
\]
Thus $r\equiv a\ov b\bmod m$ and $(ab,m)=1$. This grouping
also covers $d$ and $q/d$ with a common prime.

Apply \eqref{eq:splitcond}. By the triangle inequality
we can sum over every $D\le x^{2\omega}$ and every pair
$1\le |a|,b\le x^\omega$. For fixed $D,a,b,\chi$ we have
a product with weights $c_i(n_i)\chi(n_i)$, independent
of $m$. The scalar $\ov{\chi(r)}$ disappears on taking
absolute values. We may therefore discard the condition
that $D,a,b$ were selected by the maximum and sum over
the whole dyad $m\sim Q/D$ with $(ab,m)=1$. We have
\[
    Q/D\ge x^{1/2-\tau_0},\qquad
              x^{\nu/2}\le F/f_\chi\le x^{2\nu},
\]
so the selected estimate bounds this sum by
$O(x^{1-\sigma})$. There are $\ph(D)$ characters in
\eqref{eq:splitcond}, canceling the normalizing denominator.
The total cost is $\ll x^{1-\sigma+4\omega}$.
Together with the exceptional moduli and the estimates
used directly this proves \eqref{eq:boxmax}, and hence
both theorems.\hfill$\square$

\Needspace{6\baselineskip}
\subsect{Acknowledgements}
I thank Runbo Li for the original question on balanced
products in a fixed class with unrestricted moduli and
for the correction in \cite[Lemma~4.3]{LiFixed}. I thank
William Zhou for his preprint \cite{Zhou}. Its argument
for third-order uniformity was an important step towards
the estimate used here for the central products.

\Needspace{9\baselineskip}
\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with
the research, proofs, writing, bibliography, programming
and internal reviews. No part is claimed to have been
verified and understood by a human. The accompanying
\texttt{Heights.lean} checks the selection in
Lemma~\ref{lem:select} and several numerical inequalities
in Lean 4.35.0. The Python program
\texttt{heights\_checks.py} tests finite cases of the
arithmetic identities. These checks do not establish the
analytic estimates or the theorems on primes.

\Needspace{10\baselineskip}
\begingroup
\fontsize{10.5pt}{13pt}\selectfont

\endgroup

\end{document}